\documentclass{amsart}

\usepackage{amsmath, amssymb,epsfig, verbatim}
\usepackage{graphicx}
\usepackage{epic}
\usepackage{color}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\RR}{\mathbf R}
\newcommand{\CC}{\mathbf C}

\newcommand{\sign}{\operatorname{sign}}

\newcommand{\CP}{\mathbf{CP}}

\usepackage{tikz,booktabs}
\usepackage[hidelinks]{hyperref}

\newcommand{\PD}{\operatorname{PD}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\sm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\blowup}{\CP^2\#\overline{\CP}^2}
\colorlet{ink}{black}
\colorlet{rust}{black}
\colorlet{teal}{black}
\colorlet{soft}{black!4}

\begin{document}
\title{An exotic symplectic $\blowup$}
\author{Zolt\'an Szab\'o}
\address{Department of Mathematics, Princeton University,
Princeton, NJ 08544}
\email{szabo@math.princeton.edu}
\date{December 10, 2026}

\begin{abstract}
The main purpose of this paper is to experiment with a new gluing
construction, a \emph{cornered-folded sum}. It appears in the recent
work of Levent Alp\"oge and Claude on the smooth four-dimensional
Poincar\'e conjecture. In a recent paper Peter Kronheimer shows that
the Alp\"oge--Claude gluing can be carried out in the symplectic
category and that the resulting $4$-manifold is homeomorphic but not
diffeomorphic to $S^2\times S^2$. The starting piece is the complement of four
sections in $\CC^*\times\CP^1$. Following Kronheimer, one describes it
using the six lines joining four points in general position in $\CP^2$.
By modifying the gluing maps and performing a Luttinger surgery
the paper obtains a minimal symplectic $4$-manifold homeomorphic
but not diffeomorphic to $\CP^2$ blown up once. The proof is
computer-assisted. The computations were carried out by ChatGPT.
\end{abstract}
\maketitle

\section{Introduction}

Peter Kronheimer \cite{K}, with assistance from ChatGPT and Claude, recently showed that the homotopy $S^2\times S^2$
of Levent Alp\"oge and Claude \cite{AC} is symplectic and exotic.
We use his description of the construction in terms of six lines in
$\CP^2$. By changing the gluing maps and doing a Luttinger surgery
we get an exotic symplectic $4$-manifold homeomorphic to the
nontrivial $S^2$-bundle over $S^2$, namely $\blowup$.
The two bundles have the same Euler characteristic and signature.
Their intersection forms have opposite parity.

The search for exotic smooth structures on blowups of $\CP^2$ began
with the pioneering work of Simon Donaldson \cite{Don}. Using the
moduli spaces of solutions to the anti-self-dual Yang--Mills equations,
he showed that the Dolgachev surface $E(1)_{2,3}$ \cite{Dol}, obtained
by performing logarithmic transformations of multiplicities two and
three on two smooth fibers of the rational elliptic surface $E(1)$,
is homeomorphic but not diffeomorphic to $\CP^2\#9\overline{\CP}^2$.
Donaldson's result was extended to arbitrary blowups of Dolgachev
surfaces in \cite{FM1,FM2}, giving infinitely many distinct smooth
structures on $\CP^2\#k\overline{\CP}^2$ for every $k\geq9$.
For Donaldson's polynomial invariants, see \cite{DonPol,DK}; for further
results on the smooth classification of elliptic surfaces, see
\cite{OV2,Kot2,Bau1,Bau2,Bau3,BP,MO,MM,SS,Lis,Fri,FM3}.

The first exotic smooth structure on $\CP^2\#8\overline{\CP}^2$
was provided by the Barlow surface \cite{Bar}, a simply connected
minimal complex surface of general type with $p_g=0$ and $K^2=1$.
Using $SO(3)$ Donaldson invariants, Kotschick \cite{Kots} proved that
the Barlow surface is not diffeomorphic to the eight-fold blowup of
$\CP^2$; see also \cite{OV}.
The introduction of Seiberg--Witten invariants \cite{SW1,SW2,Wit,Mor}
and the rational blowdown construction of Fintushel and Stern \cite{FS}
led to the discovery of exotic smooth structures for $k=7$ \cite{JP7}
and $k=6$ \cite{SS6}. By combining rational blowdowns with the knot
surgery construction of Fintushel and Stern \cite{FSK,FSD}, infinitely
many distinct smooth structures were constructed for $k=5$ \cite{PSS5}.
The exotic smooth structures for $k=4,3,2$ were obtained by combining
Gompf's symplectic sum construction \cite{Gompf} with torus surgeries,
including Luttinger surgery \cite{Lut,ADK}; see \cite{AP3,AP24,BK}.
The idea is to first construct a symplectic four-manifold with the
desired Euler characteristic and signature but with large first Betti
number, and then kill the fundamental group by surgeries along
Lagrangian tori. By varying the surgery coefficients, one can obtain
infinitely many distinct smooth structures. Variants of this strategy
were used earlier in \cite{Sz}; see also \cite{FPS,ABP}.
For further studies of the $k=2,3$ examples, see
\cite{BK3,FSP,Ak2,Ak3,Kir,BK26}.

Constructing minimal simply connected symplectic four-manifolds of
signature zero has proved challenging even for relatively large Euler
characteristics; see \cite{Gompf,JPGeo,PS,JPSpin,ABBKP,AP,APSpinII,APS,ASY,BHL,APY}.
Combining Lefschetz fibrations over surfaces of genus two with torus
surgeries, Baykur and Hamada \cite{BH} obtained exotic symplectic
structures on $\#_9(\CP^2\#\overline{\CP}^2)$ and $\#_{11}(S^2\times S^2)$.
In a recent paper, Baykur \cite{Bay} reduced the number of summands to
three in both cases. His construction uses a symplectic sum along the
diagonal in $\Sigma_2\times\Sigma_2$ and a genus-two surface in $T^4$,
followed by Luttinger surgeries and knot surgery.
Nonstandard symplectic four-manifolds with the integral cohomology
ring of $S^2\times S^2$ were constructed in \cite{Akh,FPS,LP}.
For constructions of four-manifolds with the integral cohomology ring
of $\CP^2\#\overline{\CP}^2$ and nonvanishing Seiberg--Witten invariants,
see \cite{LP}.

A different approach to constructing exotic smooth structures on
$S^2\times S^2$ and $\CP^2\#\overline{\CP}^2$, using connected sums
with homotopy four-spheres, is proposed in \cite{AP26}. Assuming the
skein lasagna module calculations in OpenAI's announced disproof of
the smooth four-dimensional Poincar\'e conjecture \cite{OAI}, the
resulting manifolds would not admit symplectic structures.
For the development of skein lasagna modules and their applications to
exotic smooth structures, see \cite{MWW,MN,MaWW,MWW2,RW,Man}.

In this paper we pursue a different approach, working entirely within
the symplectic category.
The main new idea in Claude's version of the construction is to allow both corners and folding in the symplectic sum. We have two symplectic $4$-manifolds with a collection of symplectic submanifolds in each.
Now looking at just one of the sides say $M_1$, after deleting an $\epsilon$-neighborhood of the submanifolds, the boundary of the resulting manifold is a three-manifold $Y_1$ that can be decomposed along tori.
This decomposes the three-manifold into smaller building blocks that could be for example the product of  $S^1$ with a pair of pants. We do this for $M_2$ and so $Y_2$
as well.
Now we want to get rid of the boundary $Y_1$ and $Y_2$ to get a closed $4$-manifold.
This is done by treating these smaller pieces as some kind of Lego blocks and gluing them together in a
prescribed way. The strange thing is that this allows self gluing as well, some of the  blocks of $Y_1$ are glued to $Y_2$, but
we could also glue a block of $Y_i$ to another block of $Y_i$. This makes it a more flexible construction than the usual symplectic sum of Gompf \cite{Gompf}.

The idea of matching sectors at intersections goes back to Symington's three-fold sum
\cite{Sym3} and the four-fold sum of McDuff and Symington \cite{MS}.
These ideas were further developed in the pinwheel construction of Fintushel and
Stern \cite{FSP}, which was used to construct exotic smooth structures on small
four-manifolds. For other generalizations of the symplectic sum, see \cite{BayNS,TMZ}. Symington also used torus fibrations to carry out
rational blowdown symplectically \cite{SymRB,SymGen}. Kronheimer
\cite{K} showed that the particular gluing of Alp\"oge and Claude admits
a symplectic form.

In the construction at hand take four general points in $\CP^2$ and draw the six lines joining
them. Blow up the four vertices of this quadrilateral and the
intersection of the two diagonals. Delete the proper transforms of
the six lines and the four exceptional curves over the vertices.
We glue two copies of this complement. Figure~\ref{fig:pairs} compares the gluings of this paper and \cite{K}.
We now identify six vertex faces with side faces.

\begin{theorem}\label{main}
For each $n\geq 1$ there is a closed connected minimal symplectic
$4$-manifold $(X_n,\omega_n)$ with
$$\pi_1(X_n)=\ZZ/n,\qquad e(X_n)=4,\qquad \sign(X_n)=0.$$
The intersection form on $H_2(X_n;\ZZ)$ modulo torsion is
$\langle 1\rangle\oplus\langle-1\rangle$. Furthermore $c_1(\omega_n)\cdot[\omega_n]<0$.
In particular, $X_1$ is homeomorphic but not diffeomorphic to $\blowup$.
\end{theorem}

\begin{theorem}\label{infinitesmooth}
Torus surgery on $X_1$ gives infinitely many pairwise nondiffeomorphic
$4$-manifolds homeomorphic to $\blowup$.
\end{theorem}

We give a direct construction of the symplectic form in
Section~\ref{model}. The pencil of lines through the fifth point
and the pencil of conics through the four vertices give a double
cover of $\CP^1\times\CP^1$ after contracting the diagonals.
The two pencils give the bases of all eight faces the same area.

The gluing gives six disjoint Lagrangian tori. Let $E$ be the
complement of an open tubular neighborhood of one of them. The
main part of the proof is to show that $\pi_1(E)=\ZZ$ and that a
longitude generates this group. We can then get any cyclic group
$\ZZ/n$ by Luttinger surgery \cite{Lut,ADK}.

Following Kronheimer \cite{K}, we use a plane cubic. Take a reducible
cubic, the union of a conic through the four vertices and a line
through the fifth point. We get two surfaces $P,R$ of genus three
with $P^2=R^2=0$ and $P\cdot R=4$. We find an integral class having
intersection numbers $1$ and $2$ with $P$ and $R$, respectively.
Its square is $1$, so the intersection form is odd.

{\it Further examples.}
The two gluings in Figure~\ref{fig:pairs} give both parities for
$(e,\sign)=(4,0)$. Sums with corners may help answer the following
geography question \cite{AP,Gompf,PS,Stipsicz}, that asks which triples of
Euler characteristic, signature and parity of the intersection form
occur for minimal closed symplectic $4$-manifolds. Of course the same questions can be
asked by imposing conditions on $\pi_1$, for example $b_1=0$, $H_1=0$ or $|\pi_1|$ finite or $\pi_1=1$. 

This is a first write-up of the construction. We plan to give a more
detailed account with further examples and applications at a later time.

{\it Acknowledgments.}
I would like to thank Peter Kronheimer for generously sharing
an early version of his work and for some helpful discussions.
I would also like to thank
Ciprian Manolescu, Peter Ozsv\'ath, Tomasz Mrowka, Andr\'as Stipsicz
and \.{I}nan\c{c} Baykur for helpful discussions. This work was partially
supported by the Simons Collaboration Grant on New Structures in
Low-Dimensional Topology, [SFI-MPS-LDT-00014760-14, Z.S.]. 

{\it Statement on the use of AI.}
The proof is computer-assisted. It grew out of an
attempt to better understand
Peter Kronheimer's work and the Claude/Alp\"oge construction for a learning seminar at
Princeton on the disproof of the smooth
$4$-dimensional Poincar\'e conjecture. 
ChatGPT and Claude were essential in these early days in first trying to understand the Lean Code of
Alp\"oge/Claude, and then
trying to see how flexible this construction is. It is hoped that a more human write-up and also a more systematic
study of what symplectic $4$-manifolds one can construct with these new methods will follow soon. 

Sections~2--8 give the construction and a short description of  the techniques used.
These sections were mostly written by ChatGPT.

\section{The six lines}\label{arr}

Let $p_0,p_1,p_2,p_3$ be
the vertices in cyclic order, and let $o$ be the intersection of
$p_0p_2$ and $p_1p_3$. Denote the blowup by $Z$ and the usual basis of
$H_2(Z;\ZZ)$ by $h,e_0,e_1,e_2,e_3,e_*$. Here $e_*$ corresponds to $o$.
The divisor $\mathcal D$ that we delete consists of the following ten
spheres. We take the subscripts modulo four.
\begin{center}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Component & Geometric description & Class & Square\\\midrule
$V_i$ & exceptional over $p_i$ & $e_i$ & $-1$\\
$H_i$ & strict transform of the side $(i+2)(i+3)$ & $h-e_{i+2}-e_{i+3}$ & $-1$\\
$\Delta_i$ ($i=0,1$) & strict transform of the diagonal $i(i+2)$ & $h-e_i-e_{i+2}-e_*$ & $-2$\\\bottomrule
\end{tabular}
\end{center}
\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.94,x=1cm,y=1cm,thick,font=\small]
\begin{scope}
\coordinate (P0) at (0,0); \coordinate (P1) at (3.55,0);
\coordinate (P2) at (3.55,2.1); \coordinate (P3) at (0,2.1);
\draw[ink] (P0)--node[below]{$H_2$}(P1)--node[right]{$H_3$}(P2)--node[above]{$H_0$}(P3)--node[left]{$H_1$}cycle;
\draw[teal] (P0)--(P2) (P1)--(P3);
\foreach \n/\pos in {0/below left,1/below right,2/above right,3/above left}{
 \fill[ink] (P\n) circle (2pt) node[\pos]{$p_\n$};}
\fill[rust] (1.775,1.05) circle (2.2pt) node[above=2pt]{$o$};
\end{scope}
\begin{scope}[shift={(8.55,1.05)},x=1.68cm,y=1.18cm]
\foreach \i in {0,...,7}{\coordinate (N\i) at ({225+45*\i}:1);}
\draw[ink] (N0)--(N1)--(N2)--(N3)--(N4)--(N5)--(N6)--(N7)--cycle;
\draw[teal,densely dashed] (N1)--(N5) (N3)--(N7);
\draw[rust,double=white,double distance=1.2pt] (N0)--(N4);
\draw[white,line width=5pt] (N2)--(N6);
\draw[rust,double=white,double distance=1.2pt] (N2)--(N6);
\foreach \i/\lab/\pos in {0/V_0/below left,1/H_2/below,2/V_1/below right,3/H_3/right,4/V_2/above right,5/H_0/above,6/V_3/above left,7/H_1/left}{
 \fill[ink] (N\i) circle (1.75pt) node[\pos,inner sep=3pt]{$\lab$};}
\end{scope}
\end{tikzpicture}
\caption{The six lines and the intersection graph after contracting the diagonals. Dashed edges correspond to intersections of opposite sides. Double edges correspond to the two singular points.}
\label{fig:div}
\end{figure}

Each $V_i$ and $H_i$ meets three other curves. Thus the corresponding
part of the boundary is a circle bundle over a sphere with three holes.
We call it a face and use the same letter for the curve and the face.
A diagonal meets just two curves. Its contribution to the boundary
is $T^2\times I$. We contract the two diagonals and describe the
resulting corners in Section~\ref{model}. Denote the compact manifold
with these eight faces by $U$. Its interior is $Z\setminus\mathcal D$.

{\it The pencil of lines through $o$.}
Choose coordinates $[T:V:H]$ so that
\begin{align*}
p_0&=[0:0:1],&p_1&=[1:1:0],&o&=[0:1:0],\\
p_2&=[0:1:1],&p_3&=[1:0:0].
\end{align*}
Put $t=T/H$, $v=V/H$. Note that we kept the exceptional curve over
$o$. It gives the section $v=\infty$. We get
\begin{equation}\label{open}
 U^\circ=Z\setminus\mathcal D
 =\{(t,v)\in\CC^*\times\CP^1\mid v\notin\{0,t,1,1+t\}\}.
\end{equation}
The four points deleted from a general fiber correspond to
$H_1,H_2,H_0,H_3$ in this order. For $t=\pm1$ only three points are
deleted. Thus $e(U)=(-2)(-2)+2(-1)=2$.

{\it The conic and the line.}
Take for example
$$C\colon V(V-T-H)+2TH=0,\qquad L\colon T=2H.$$
Using the same letters for their proper transforms we have
$$ C=2h-\sum_{i=0}^3 e_i,\qquad L=h-e_*,\qquad C+L=-K_Z.$$
Both have square zero and they intersect at the two roots of
$v^2-3v+4=0$. The conic meets each $V_i$ once and the line meets each
$H_i$ once. These are all their intersections with $\mathcal D$.
Thus on each pair of pants there is a marked point. We choose the
gluing maps to match these points.

{\it Meridians.}
Orient all meridians using the complex orientation of the normal
bundle. Write $v_i,h_i,\delta_i$ for the meridians of $V_i,H_i,\Delta_i$.
By the exact sequence of $(Z,Z\setminus\mathcal D)$, $H_1(U;\ZZ)$ is
generated by the ten meridians with relations given by intersecting the
six basis elements of $H_2(Z;\ZZ)$ with the divisor. This gives
\begin{equation}\label{div}
 \delta_1=-\delta_0,\qquad \sum_i h_i=0,\qquad
 v_i=h_{i+1}+h_{i+2}+(-1)^i\delta_0.
\end{equation}
In particular $H_1(U;\ZZ)$ is freely generated by $h_1,h_2,h_0,\delta_0$.

Number the three boundary circles of each pair of pants $0,1,2$
and orient them as positive meridians of the punctures. The neighboring faces are given by
\begin{equation}\label{neighbors}
 \begin{array}{c|ccc}
      &0&1&2\\\hline
 V_i&H_{i+1}&H_{i+2}&V_{i+2}\\
 H_i&V_{i+2}&V_{i+3}&H_{i+2}
 \end{array}
\end{equation}
For a face $F$ let $\mu_F$ be the normal circle. If $F'$ is the
neighbor at circle $k$, choose the following lift of this circle.
\begin{equation}\label{lift}
 \lambda_{F,k}=\begin{cases}
 \mu_{\Delta_{i\bmod2}}-\mu_F & F=V_i,\ k=2,\\
 \mu_{F'}-\mu_F & F=H_i,\ k=1,\\
 \mu_{F'} & \text{otherwise}.
 \end{cases}
\end{equation}
Here $2\mu_\Delta=\mu_F+\mu_{F'}$ at a contracted diagonal, as we
will see in Section~\ref{model}.

These lifts are the boundary values of a section over each pair of pants.
Indeed the sum of the three lifts is a multiple of the normal circle.
By \eqref{div} the sum is zero in $H_1(U)$ and the normal circle has
infinite order there. So the sum is already zero in the face. Relative
to any section the three winding numbers therefore add up to zero,
which is the condition for extending the prescribed boundary values.

\section{The gluing maps}\label{table}

Take two copies $U_+,U_-$ of $U$ with forms $\Omega,-\Omega$.
In $U_+$ we identify $H_1^+$ with $H_2^+$ and in $U_-$ we identify
$V_2^-$ with $V_3^-$. Each of the other six pairs consists of a
vertex in one copy and a side in the other.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.06cm,y=1cm,semithick,font=\small]
\node[anchor=east] at (-.85,0) {Original};
\node[anchor=east] at (-.85,-3.15) {This paper};
\foreach \lab [count=\i from 0] in {V_0,V_1,H_0,H_1,V_2,V_3,H_2,H_3}{
 \node[inner sep=1.6pt] (p\i) at (\i,.53) {$\lab$};
 \node[inner sep=1.6pt] (m\i) at (\i,-.53) {$\lab$};
}
\foreach \s/\y in {+/0.53,-/-.53,+/-2.62,-/-3.68}{
 \node at (-.76,\y) {$U_{\s}$};
}
\draw (p0.north) to[out=85,in=95] (p1.north);
\draw (m0.south) to[out=-85,in=-95] (m1.south);
\draw (p2)--(m3);
\draw[preaction={draw=white,line width=3pt}] (p3)--(m2);
\foreach \i in {4,5,7}{\draw(p\i)--(m\i);}
\draw[very thick] (p6)--(m6);
\foreach \lab [count=\i from 0] in {H_1,H_2,V_0,V_1,V_2,V_3,H_0,H_3}{
 \node[inner sep=1.6pt] (u\i) at (\i,-2.62) {$\lab$};
}
\foreach \lab [count=\i from 0] in {V_2,V_3,H_0,H_1,H_3,H_2,V_1,V_0}{
 \node[inner sep=1.6pt] (v\i) at (\i,-3.68) {$\lab$};
}
\draw (u0.north) to[out=85,in=95] node[above,inner sep=1pt,font=\scriptsize] {$5$} (u1.north);
\draw (v0.south) to[out=-85,in=-95] node[below,inner sep=1pt,font=\scriptsize] {$7$} (v1.south);
\draw[very thick] (u2)--node[right,font=\scriptsize] {$0$} (v2);
\foreach \i/\r in {3/1,4/2,5/3,6/4,7/6}{
 \draw (u\i)--node[right,font=\scriptsize] {$\r$} (v\i);
}
\end{tikzpicture}
\caption{The original identifications of \cite{AC}, as drawn in \cite[Figure~2]{K}, and the new identifications. The numbers refer to the rows of the table. The thick edges indicate where the Dehn twist is used.}
\label{fig:pairs}
\end{figure}

Let $s=1$ for a gluing within a copy and $s=-1$ otherwise. In the
basis $(\mu_F,\lambda_{F,k})$ write the two angles as $\phi,\psi$,
both of period $2\pi$. The map near a boundary circle is
\begin{equation}\label{M}
 \binom{\phi'}{\psi'}=M_s(j)\binom{\phi}{\psi},
 \qquad M_s(j)=\begin{pmatrix}-s&j\\0&s\end{pmatrix}.
\end{equation}
Thus $j$ counts the turns in the normal direction as we go once around
the puncture. Here are the eight maps. The fourth column gives the
images of the circles $0,1,2$ in that order.
\begin{center}
\begin{tabular}{ccccc}
\toprule Row & Source & Target & Target circles & Windings $j$\\\midrule
0&$V_0^+$&$H_0^-$&$**2$&$(\ast,\ast,1)$\\
1&$V_1^+$&$H_1^-$&102&$(0,2,-2)$\\
2&$V_2^+$&$H_3^-$&012&$(0,1,-1)$\\
3&$V_3^+$&$H_2^-$&012&$(0,0,0)$\\
4&$H_0^+$&$V_1^-$&210&$(0,-1,1)$\\
5&$H_1^+$&$H_2^+$&201&$(-1,1,0)$\\
6&$H_3^+$&$V_0^-$&210&$(0,-1,1)$\\
7&$V_2^-$&$V_3^-$&201&$(0,0,0)$\\\bottomrule
\end{tabular}
\end{center}
For example, circle $0$ in row $1$ gives
$\mu_{H_2^+}=-(\mu_{V_0^-}-\mu_{H_1^-})$ by \eqref{lift}.
Since $M_s(j)^2=I$, in the reverse direction we use the same $j$ at
the corresponding circle.

{\it Row $0$.}
First do rows $1$ through $7$. The point of row $5$ is that it
identifies circles $0$ and $1$ on the base of $V_0^+$. Row $7$ does the
same for $H_0^-$. In both cases we get a punctured torus whose boundary is circle $2$. This explains the stars in row $0$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\begin{scope}
\draw[ink,fill=soft] (0,0) ellipse (2.05 and 1.03);
\foreach \x in {-1,1}{\draw[ink,fill=white] (\x,0) circle (.46);}
\draw[->,teal] (-.54,0) -- (.54,0) node[midway,above] {$T$};
\draw[->,rust] (-.42,0) arc[start angle=0,end angle=105,radius=.58];
\node[rust] at (-1.57,.5) {$B$};
\node at (-1,0) {$0$};\node at (1,0) {$1$};
\node at (0,-.79) {$2$};
\end{scope}
\draw[->,ink] (2.3,0)--node[above] {glue} (3.62,0);
\begin{scope}[xshift=5.65cm]
\fill[soft] (-1.55,-1.03) rectangle (1.55,1.03);
\draw[teal] (-1.55,-1.03) rectangle (1.55,1.03);
\foreach \y in {-1.03,1.03}{\draw[->,teal] (-.2,\y)--(.2,\y);}
\foreach \x in {-1.55,1.55}{\draw[->,teal] (\x,-.2)--(\x,.2);}
\draw[ink,fill=white] (.7,.37) circle (.36);\node at (.7,.37) {$2$};
\draw[dashed,ink] (-.95,-1.03)--(-.95,1.03);
\draw[->,rust] (-.6,-1.03)--(-.6,.62);
\draw[rust] (-.6,.62)--(-.6,1.03);
\node[rust,right] at (-.59,.53) {$B$};
\draw[->,teal] (-1.55,-.46)--(.43,-.46);
\draw[teal] (.43,-.46)--(1.55,-.46);
\node[above,teal] at (.12,-.46) {$T$};
\node[below,ink] at (-.95,-1.04) {identified circle};
\end{scope}
\end{tikzpicture}
\caption{Identifying circles $0$ and $1$ gives a punctured torus. The arc $T$ becomes a closed curve.}
\label{fig:seam}
\end{figure}
Let $B$ be a parallel copy of circle $0$, and $T$ a curve crossing
the identified circle once with $T\cdot B=1$. Choose these curves
away from the marked point. Reflect the rectangle in
Figure~\ref{fig:seam} across a vertical line, reversing $T$, and
then, following Kronheimer \cite{K}, twist once about $T_-$. Choose the sign of the Dehn twist so
that on first homology the map is
\begin{equation}\label{torusmap}
 T_+\longmapsto -T_-,\qquad B_+\longmapsto B_--T_- .
\end{equation}
We check the winding number in row $0$ in Section~\ref{model}.

{\it The six tori.}
Start at an intersection of two faces. Cross the first face by its
gluing map. At the image point cross the other face and continue.
The table gives the successive rows and the boundary circles where
we cross. A minus sign means that we use the inverse map.
\begin{equation}\label{walktable}
\begin{array}{c|c|c|l}
 &\text{rows in order}&\text{circles}&\text{initial corner}\\\hline
 C_1&(0,-3,1,-2)&2222&V_0^+\cap V_2^+\\
 C_2&(1,-6,5)&002&V_1^+\cap H_2^+\\
 C_3&(1,-7,-6)&112&V_1^+\cap H_3^+\\
 C_4&(2,-4,3,-6)&0101&V_2^+\cap H_3^+\\
 C_5&(2,7,-4)&102&V_2^+\cap H_0^+\\
 C_6&(3,-4,-5)&102&V_3^+\cap H_1^+
\end{array}
\end{equation}
For instance in $C_2$ we arrive successively at
$$H_1^-\cap V_0^-,\qquad H_3^+\cap H_1^+,\qquad H_2^+\cap V_1^+.$$
The six cycles account for $20$ of the $24$ corners. The remaining
four were used to form the two punctured tori.

Each cycle gives a tubular neighborhood $T^2\times D^2$ of a torus.
Four have three sectors and two have four. We remove the interior of a
smaller neighborhood of the torus at $C_2$ to obtain $E$.

\section{The symplectic form}\label{model}

We first construct a form on $U$ for which the bases of all eight
circle bundles have area one. We then extend the form across the
identified faces and check the six corners in \eqref{walktable}.

{\it Two pencils.}
We use the coordinates of \cite[Section~5]{K} and the two quadrics $TH$ and
$V(V-T-H)$, denoted by $A$ and $B$ respectively in \cite[Appendix~B]{K}.
Consider the map to $Q=\CP^1\times\CP^1$ given by
$$ t=\frac{T}{H},\qquad r=\frac{V(V-T-H)}{TH}.$$
The first pencil has base point $o$. The second is the pencil of
conics through $p_0,\ldots,p_3$. Its two generators meet transversely
at these four points. Thus both maps are defined on $Z$. Their fiber
classes are $L$ and $C$, respectively. The curves of
Section~\ref{arr} are the fibers $t=2$ and $r=-2$.
For fixed $t,r$ we have
$$v^2-(1+t)v-rt=0.$$
Completing the square gives a double cover $\pi\colon S\to Q$.
In homogeneous coordinates $[T:H],[A:B]$ on $Q$, with $r=A/B$,
the equation is
\begin{equation}\label{doublecover}
 Y^2=B\big((T+H)^2B+4THA\big).
\end{equation}
Here $Y$ is a fiber coordinate in $\mathcal O_Q(1,1)$.
The branch curves are $B=0$ and the graph
$[A:B]=[-(T+H)^2:4TH]$. They cross transversely at $(t,r)=(0,\infty)$
and $(\infty,\infty)$.

Let us check that $S$ is obtained from $Z$ by contracting just the
two diagonals. For $H=B=1$ we have $Y=2v-1-t$. The equation
$rt=v(v-1-t)$ is the graph of the conic pencil, including the
blowups at $(t,v)=(0,0),(0,1)$. Interchanging $T,H$ gives the other
two blowups, using $v/t$ in place of $v$.

Near $r=\infty$ put $s=1/r$ and use the chart $H=A=1$.
Then
\begin{equation}\label{branchchart}
 Y=s(2v-1-t),\qquad Y^2=s\big((1+t)^2s+4t\big).
\end{equation}
On the blowup at $o$ put $\lambda=H/V$. We have
$$s=\frac{t\lambda^2}{1-(1+t)\lambda},\qquad
 Y=\frac{t\lambda(2-(1+t)\lambda)}{1-(1+t)\lambda}.$$
For $t\ne0$ finite, $Y$ is a local coordinate along the fiber at
$\lambda=0$. At $t=0$ the proper transform of the diagonal maps to
$s=Y=0$. Near its two vertices $s$ is the second chart of the blowup,
with $t=sv(v-1-t)$. These formulas and the ones with $T,H$
interchanged account for all of $Z$.

At the first singular point set $x=s$, $z=t+(1+t)^2s/4$ and $w=Y/2$.
Then $w^2=xz$, so we have the quotient of a ball in $\CC^2$ by
simultaneous negation, with
$$x=\xi^2,\qquad z=\eta^2,\qquad w=\xi\eta.$$
The two branches of $t=0$ lift to the lines $\eta=\pm\xi/2$. Use a
linear change of coordinates taking these lines to the two axes.
The chart at the other singular point is the same.

{\it A form on the double cover.}
Let $\beta$ be the sum of the Fubini--Study forms on the two factors
of $Q$, each of integral one, and choose a Hermitian metric on $\mathcal O_Q(1,1)$.
On its total space, with projection $\pi_0$, take
$$\pi_0^*\beta+\epsilon\,dd^c\|Y\|^2,$$
where $dd^c=i\partial\bar\partial$. This is K\"ahler near $S$ for
small $\epsilon>0$. Indeed in a local trivialization the horizontal
block is positive up to an error $O(\epsilon)$, the vertical block is
$\epsilon$ times a positive function and the mixed terms are
$O(\epsilon)$. Completing the square gives positivity uniformly on
a compact neighborhood of $S$.

For the local changes at the quotient points and crossings we follow
the proof of \cite[Lemma~7.1]{K}.
Restrict the form to the smooth part of $S$. In each of the two
quotient charts its lift is positive away from the origin and
semipositive at the origin. Add
$$\delta\,dd^c\big(\chi(|u|)|u|^2\big)$$
in the ball, where $u\in\CC^2$ and $\chi$ is one near zero and zero
near the boundary. This invariant form is positive near zero and,
for sufficiently small $\delta>0$, remains positive on the annulus
where $\chi$ changes.

Call the resulting form $\Omega$. All the changes are exact. In a quotient chart the change in the
integral over a branch is half the integral of an exact form on a
disk whose primitive vanishes near the boundary. Thus we can compute
the areas on $Z$ using the class $L+C$. In particular
$$\int_{V_i}\Omega=\int_{H_i}\Omega=1,\qquad
  \int_C\Omega=\int_L\Omega=2.$$
Equivalently each vertex maps with degree one to the conic pencil
and each side with degree one to the pencil of lines. The other
projection is constant in each case.

We arrange product coordinates at every intersection, including the
marks and the two points of $C\cap L$. Choose local holomorphic
coordinates taking the two curves to the axes, and a potential $F$
with $F=O(|u|^2)$, subtracting its constant and linear terms.
For a positive diagonal Hermitian form $D$ replace $F$ by
$F+\chi(D-F)$. With $a=|u|$ the error in the convex combination of
the two complex Hessians is bounded by a constant times
$|a\chi'|+|a^2\chi''|$. Taking the cutoff over a sufficiently long
interval in $\log a$ makes this smaller than a common positive lower
bound for the Hessians. At a quotient point average the potential
under negation first. Rescaling the two coordinates gives the
standard form near the crossing, without changing the areas.

{\it The boundary of $U$.}
We recall the elementary argument we use to put the form in normal
coordinates, cf.~\cite{Moser}. If $\omega_1-\omega_0=d\gamma$ and
$\omega_t=(1-t)\omega_0+t\omega_1$ is symplectic, solve
$\iota_{X_t}\omega_t=-\gamma$. The flow $f_t$ satisfies
$$ \frac{d}{dt} f_t^*\omega_t
=f_t^*(d\gamma+d\iota_{X_t}\omega_t)=0.$$
It fixes the set where $\gamma=0$. In the local applications below
the vector field vanishes on the submanifold in question, so the flow
exists up to time one on a smaller neighborhood.

In a normal disk to a component of the divisor write $z=re^{i\theta}$
and $\rho=r^2/2$. Let $\alpha$ be a connection on the unit circle
bundle, equal to $d\theta$ in the product charts, and denote the area
form on the component by $\beta_F$. With $\pi_F$ the bundle projection
we can write
\begin{equation}\label{normal}
 \Omega=\pi_F^*\beta_F+d(\rho\alpha),\qquad
 \alpha(\partial_\theta)=1.
\end{equation}
Indeed choose a tubular map identifying the fibers with the symplectic
normal planes, keeping the product charts fixed. The two forms agree
along the zero section as bilinear forms, so their interpolation is
symplectic nearby. For their difference $\tau$ a primitive is
$\int_0^1\iota_{\partial_t}H^*\tau\,dt$ where $H(t,z)=tz$ in the
fibers. It vanishes on the zero section and throughout the product
charts. The preceding argument proves \eqref{normal}.

Keep the angle at $\rho=0$ and use $\rho$ as boundary coordinate
\cite{Kar}. The reason for this choice is that $r\,dr\wedge d\theta
=d\rho\wedge d\theta$ is then nondegenerate up to the boundary.
At a crossing we get
\begin{equation}\label{local}
 d\rho_1\wedge d\theta_1+d\rho_2\wedge d\theta_2,
 \qquad \rho_1,\rho_2\geq0 .
\end{equation}
This defines $U$. Each face is a circle bundle over a pair of pants of
area one. The kernel of the form on the face is the circle direction.

At a contracted diagonal we still have to divide by the simultaneous
half-turn. This action is free even at the corner. In units of a full
turn the angular lattice is
$$\ZZ^2+\ZZ(\tfrac12,\tfrac12).$$
Near a general point of the first diagonal, keep $v$ fixed and
take $t$ once around zero. Then $s=t/(v(v-1-t))$ goes once around
zero and $\eta/\xi=w/x=v-(1+t)/2$ stays close to a constant.
The lift therefore makes a simultaneous half-turn. This remains
true after the linear change taking the branches to the axes.
The diagonal meridian is $(1/2,1/2)$, proving the relation used
in \eqref{lift}. For the first face the basis is $(1,0),(-1/2,1/2)$.
The angles and their dual coordinates are
\begin{equation}\label{index}
 (\phi,\psi)=(\theta_1+\theta_2,2\theta_2),\qquad
 (u,v)=\big(\rho_1,(\rho_2-\rho_1)/2\big).
\end{equation}
The form is $du\wedge d\phi+dv\wedge d\psi$. Similarly at circle $1$
of $H_i$ the basis in \eqref{lift} gives
$$(\phi,\psi)=(\theta_H+\theta_V,\theta_V),\qquad
(u,v)=(\rho_H,\rho_V-\rho_H).$$

{\it Gluing two faces.}
Write $q=(\phi,\psi)^t$, $p=(u,v)^t$. Near a corner extend the map
\eqref{M} by the dual change of coordinates with the appropriate sign,
\begin{equation}\label{collar}
 q'=M_s(j)q,\qquad
 p'=sM_s(j)^{-t}p=\binom{-u}{v+sju}.
\end{equation}
Indeed $du'\wedge d\phi'+dv'\wedge d\psi'
=s(du\wedge d\phi+dv\wedge d\psi)$, so the signed forms agree and
the two pieces lie on opposite sides of $u=0$. Near a marked point with base coordinate $z$ use
$$(u,\phi,z)\longmapsto(-u,-s\phi,z_s),\qquad z_1=z,\quad z_{-1}=\bar z.$$
In particular the normal framing of the surface $z=0$ is preserved
up to a constant reflection.

For rows $1$ through $7$ choose a diffeomorphism $f$ of the pairs of
pants of sign $s$ with the required permutation of boundary circles.
One can permute the holes of a sphere, reflect if necessary and
adjust on collars and on the marked disk to give the specified maps.
On the boundary collars the base map is $(v,\psi)\mapsto(v,s\psi)$.
Thus $\beta_F$ and $s f^*\beta_{F'}$ agree there and on the marked disk.
They have equal integrals. Their difference has a primitive supported
away from these sets. To see this, split the difference into forms
supported in coordinate disks in the remaining connected surface.
Transfer their integrals along chains of overlapping disks by adding
and subtracting bump forms of integral one in the overlaps. This
reduces to a compactly supported form $g\,dx\wedge dy$ of integral
zero in a rectangle. Write $b(y)=\int g(x,y)\,dx$, and take a bump
function $a(x)$ of integral one. A compactly supported primitive is
$$\left(\int_{-\infty}^x(g(t,y)-a(t)b(y))\,dt\right)dy
-a(x)\left(\int_{-\infty}^y b(t)\,dt\right)dx.$$
Applying the flow above to the two positive area forms gives
$f^*\beta_{F'}=s\beta_F$ after an isotopy fixed near the boundary
and the mark.

The map of the fibers has the form $\phi'=-s\phi+\gamma(x)$.
The three degrees of $\gamma$ add up to zero in each row. Hence
$\gamma$ extends over the pair of pants and we can take it zero near
the mark. Fix the angular origins in all crossing charts first.
We can prescribe the constants of $\gamma$ separately on the three
boundary circles, so the maps in \eqref{collar} have no translations.

It remains to extend over a collar of the face. We give the argument
since we need to keep \eqref{collar} fixed at the ends, cf.~\cite{Gotay}.
First extend the map by sending an inward transverse field to an
outward one, using the prescribed maps wherever they are defined.
Such fields can be interpolated since outward vectors form a convex
set. To extend a closed form $\omega$ across $u=0$, use
$$\omega=\operatorname{pr}^*(\omega|_{u=0})+
 d\int_0^u(\iota_{\partial_t}\omega)|_t\,dt.$$
Here $\operatorname{pr}$ is the collar projection. Extend the primitive
smoothly, using a partition of unity to keep the given extensions on
the product regions.

The two signed forms now agree on vectors tangent to the face. The
common kernel on the face is generated by the normal circle. Both
forms pair it with a transverse vector with the same sign, since
the transverse direction reverses, the circle map has degree $-s$
and the sign of the form changes by a factor of $s$. Thus the linear
interpolation is nondegenerate along the face and on a smaller collar.
The displayed primitive for the difference vanishes on the face
and on the product regions. Applying the flow once more gives the
required symplectic identification.

{\it The punctured tori.}
At a corner we can use either of the two faces to give coordinates.
Put
\[
 S=\sm{0}{1}{1}{0},\qquad W=\sm{1}{1}{1}{0},\qquad
 D=\sm{1}{0}{2}{-1}.
\]
By \eqref{lift} the changes from $V_i$ to $H_{i+1}$ and $H_{i+2}$
are $W$ and $S$, respectively. Between two sides the change is $S$
and between opposite vertices it is $D$. For the latter note that
$\mu_{V'}=\mu_V+2\lambda_V$ and $\lambda_{V'}=-\lambda_V$.

Read rows $5$ and $7$ in the coordinates of $V_0^+$ and $H_0^-$,
going from circle $0$ to circle $1$. The two changes are
\begin{equation}\label{seam}
 S M_{+1}(1) W=\sm{1}{0}{0}{-1},\qquad
 W M_{+1}(0) S=\sm{1}{-1}{0}{-1}.
\end{equation}
If the upper right entry is $\kappa$, the dual change is
$(u,v)\mapsto(u,\kappa u-v)$. In the first case $v'=-v$.
In the second the sectors are $v\geq0$ and $v'\geq-u'$.
Since $v'=-u-v$, the second inequality is $v\leq0$.
Thus in both cases the two sectors form a half-plane $u\geq0$.
The face is now a circle bundle over the punctured torus in
Figure~\ref{fig:seam}.

To trivialize this bundle change the fiber angle to
$\widetilde\phi=\phi+d_i\psi$ at circle $i$, where
$$(d_0,d_1,d_2)=(\kappa,0,-\kappa).$$
The angles agree at the identified circles since $d_0+d_1=\kappa$,
and extend over the pair of pants since $\sum d_i=0$.
Use $\widetilde\phi_-=\widetilde\phi_+$ over \eqref{torusmap}.
As $\kappa_+=0,\ \kappa_-=-1$ and $\psi_-=-\psi_+$ at circle $2$,
we get $\phi_-=\phi_++\psi_+$. This gives row $0$. The same area
and collar arguments apply to these two faces, with circle $2$ and
the marks fixed as before.

{\it The corners.}
There are two things to check for each cycle in \eqref{walktable}.
The angles have to return to their original values and the sectors
have to go around the origin exactly once. Let $L_iq$ be the angles
before step $i$, $\epsilon_i$ the sign of the copy, and $Q_i$ the
change to the other face after crossing. Starting with $L_1=I$ and
$\epsilon_1=1$, compute
\begin{equation}\label{develop}
 L_{i+1}=Q_i M_{s_i}(j_i)L_i,\qquad
 \epsilon_{i+1}=s_i\epsilon_i,\qquad
 n_i=\epsilon_i L_i^{-1}\binom10 .
\end{equation}
The dual coordinates are $\epsilon_i L_i^{-t}p$. Thus the sector
between crossings $i$ and $i+1$ is given by
$$p\cdot n_i\leq0,\qquad p\cdot n_{i+1}\geq0.$$
Here is the calculation, with $J=W^{-1}$.
\begin{center}\small
\begin{tabular}{clll}
\toprule & $j_i$ in traversal order & $Q_i$ in traversal order & $n_i$ in cyclic order\\\midrule
$C_1$&$1,0,-2,-1$&$S,D,S,D$&$(1,0),(-1,1),(-1,-1),(-1,-2)$\\
$C_2$&$0,1,0$&$J,S,J$&$(1,0),(-1,1),(0,-1)$\\
$C_3$&$2,0,0$&$S,D,S$&$(1,0),(-2,1),(0,-1)$\\
$C_4$&$0,-1,0,-1$&$S,J,S,J$&$(1,0),(0,1),(-1,0),(0,-1)$\\
$C_5$&$1,0,0$&$J,D,S$&$(1,0),(-2,1),(0,-1)$\\
$C_6$&$0,1,-1$&$J,S,S$&$(1,0),(-1,1),(0,-1)$\\\bottomrule
\end{tabular}
\end{center}
For example, $C_2$ crosses rows $1,-6,5$, so the signs are $-1,-1,1$.
Thus
\[
 L_2=JM_{-1}(0)=\sm{0}{-1}{1}{1},\quad
 L_3=SM_{-1}(1)L_2=\sm{-1}{-1}{1}{0},\quad
 L_4=JM_1(0)L_3=I.
\]
In each row the final matrix is $I$ and the final sign is $+1$.
The determinants of consecutive normals are positive. Reading each
row from left to right we see that the normals make one turn
(Figure~\ref{fig:cap}).
\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.89,font=\small,>=stealth]
\foreach \shift/\lab/\angles in {0/{C_1}/{90,225,315,333.435},3.55/{C_2, C_6}/{90,225,360},7.1/{C_3, C_5}/{90,243.435,360},10.65/{C_4}/{90,180,270,360}}{
 \begin{scope}[xshift=\shift cm]
 \fill[soft] (0,0) circle(1.15);
 \draw[teal,thin] (0,0) circle(1.15);
 \foreach \ang [count=\k] in \angles {
 \draw[ink,thick] (0,0)--(\ang:1.15);
 \node[font=\scriptsize] at (\ang:1.38) {$\k$};}
 \fill[rust] (0,0) circle (1.8pt);
 \node[below] at (0,-1.55) {$\lab$};
 \end{scope}}
\end{tikzpicture}
\caption{The normal disks for the six cycles. Rotating $n_i$ through $\pi/2$ gives the $i$-th ray.}
\label{fig:cap}
\end{figure}

There are no angular translations, so the return map fixes every
point of the torus. In the $i$-th sector the coordinates are
$(L_i q,\epsilon_i L_i^{-t}p)$. The factor $\epsilon_i$ cancels the
sign of the form on that copy. Thus we get $T^2\times D^2$ with form
\begin{equation}\label{cot}
 \omega=dp_1\wedge dq_1+dp_2\wedge dq_2 .
\end{equation}
In particular the torus $p=0$ is Lagrangian. At a contracted diagonal
the two meridians span a sublattice of index two, but the whole torus
remains at the center of the disk.
One can first cut out the six small disks in the $p$ coordinates,
apply the collar argument outside smaller disks, and then use
\eqref{cot} on the overlaps. The quotient is Hausdorff since each
corner cycle has finite length and its return map is the identity.
Indeed the equivalence relation is a finite union of closed graphs,
first for the seven identifications and then after row $0$.
We have constructed the symplectic manifold $E$ by leaving out the
interior of the neighborhood at $C_2$. Both marked surfaces are disjoint from this neighborhood.

\section{The fundamental group}\label{vk}

\begin{proposition}\label{ext}
The group $\pi_1(E)$ is infinite cyclic. The circle $\ell=-\mu_{H_3^+}$ at the corner $H_3^+\cap H_1^+$ of
$C_2$ represents a generator.
\end{proposition}

Let $G=\pi_1(E)$. We first show that the images of $\pi_1(U_+)$ and
$\pi_1(U_-)$ in $G$ are abelian. In fact the commutator subgroup of
each image is generated by one element. Two of the triangles in \eqref{walktable} show that for $U_+$ the
order of this element divides both $3$ and $5$. The identification in row $6$ shows that the image
of $\pi_1(U_-)$ is also abelian. In Section~\ref{whole} we show that either
image is all of $G$. We then compute $H_1(E;\ZZ)$.

{\it Applying van Kampen.}
Cut out all six torus neighborhoods for the moment. This just shortens the collars
of the corners in each copy of $U$. Insert a cylinder $F\times I$ for
each identification of a face $F$. First do rows $1$ through $7$.
The cylinders for rows $5$ and $7$ complete the two circle bundles
over punctured tori. Attach the cylinder for row $0$ along these
bundles. Finally put back all the neighborhoods except the one at $C_2$.

Choose a basepoint in each copy and use a path through row $0$ to
identify the two basepoints. We traverse products of paths from left
to right. For a path $\gamma$ between the basepoints crossing row $i$,
write $h_i=\gamma^{-1}$. Thus $h_i$ conjugates the image of the source face
to the image of the target face. If $A,A'$ are the images of the two
copies at the ends of this path, changing the paths in the copies
replaces $h_i$ by an element of $A'h_iA$.

By van Kampen the two groups and the seven remaining paths generate
$G$. For each cylinder we identify the images of its fundamental group
by the indicated conjugation. Gluing in each torus neighborhood adds one relation since the map
$\pi_1(T^3)\to\pi_1(T^2\times D^2)$ is onto with kernel generated by
the meridian. The meridian crosses the faces in the order given in
\eqref{walktable}. In particular for any one of the cycles involving
only rows $1$ through $7$ we can choose the paths so that the product
of the conjugating elements, in reverse order, is one. Just follow the
boundary of the normal disk, inserting a path to the basepoint and
back between consecutive crossings. We can make this choice separately
for each disk.

{\it The group of the complement.}
Use the pencil \eqref{open} with $0<t_0<1$ and basepoint $v=\infty$.
Choose meridians $a,b,c,d$ of $0,t_0,1,1+t_0$ in this order so that
$abcd=1$. Take the usual paths to the punctures, disjoint except at the basepoint, so that a
positive loop about consecutive points gives the corresponding
product. Let $u$ be the section loop around $t=0$.

\begin{lemma}\label{cluster}
The elements $a,b,c,d,u$ generate $\pi_1(U)$ and $[b,c]=1$. The
meridians of the eight faces can be chosen as follows.
\begin{equation}\label{marks}
\begin{array}{c|cccc}
 i&0&1&2&3\\\hline
 V_i &p=uab&w=u^{-1}bd&r=ucd&q=u^{-1}ac\\
 H_i &c&a&b&d
\end{array}
\end{equation}
Each vertex meridian commutes with the two side meridians in its
expression. Furthermore $a,b,p$ can be based together on $V_0$ and
$a,c,q$ on $V_3$.
\end{lemma}

\begin{proof}
Delete the fibers over $1,-1$. We have a bundle of four-punctured
spheres with a section. Putting the two fibers back kills the two
corresponding section loops. Indeed each deleted fiber is connected
and a disk transverse to it gives a meridian. This proves the
generation statement. At $t=1$ the two middle points come together.
The monodromy is a full twist, conjugating $b,c$ by $bc$ or its
inverse. Since the section loop is now trivial, $[b,c]=1$.

Near $p_0$ put $(x,y)=(t,v)$ and near $p_2$ put $(x,y)=(t,v-1)$.
The two sides are $y=0,y=x$. In the blowup chart $(x,y/x)$ an
exceptional meridian is
$$x=\epsilon e^{i\theta},\qquad y=R e^{i\theta},\qquad
0<\epsilon\ll R\ll1.$$
On the torus $|x|=\epsilon, |y|=R$ this is the product of the two
coordinate circles. The first gives $u$, using a path to the section
outside the two small disks containing the pairs of punctures.
The second encloses the pair in question. This gives $uab$ and
$ucd$. In the same chart the meridians about $y/x=0,1$ lie on the
vertex face and commute with its normal circle. Use the same path from the basepoint
to the chart for all three meridians.

At infinity use $s=1/t,\ z=v/t$. In the original order the punctures
are $0,1,s,1+s$. Go from $t_0$ to a large positive real number with a
small detour above $1$. The two middle points undergo a half twist.
The change $(b,c)\mapsto(bcb^{-1},b)$ or its inverse just interchanges
$b,c$ since they commute. The other two paths can be kept fixed
outside the disk of the twist. Thus the pairs near $p_3,p_1$ are
$(a,c)$ and $(b,d)$. The same argument with section loop $u^{-1}$
gives $q,w$, including the common basing on $V_3$.
\end{proof}

{\it The commutator subgroup.}
Write $[g,h]=ghg^{-1}h^{-1}$. Since $p$ commutes with $a,b$ it commutes
with $u=p(ab)^{-1}$. Similarly $q$ commutes with $u=acq^{-1}$.
Thus the two subgroups $\gen{a,u}$ and $\gen{p,q}$ commute. Together
they generate $\pi_1(U)$. In fact $cd=(ab)^{-1}$ and $bd=(ac)^{-1}$
give
\begin{equation}\label{subs}
 b=a^{-1}u^{-1}p,\qquad c=a^{-1}u q,\qquad
 r=u^2p^{-1},\qquad w=u^{-2}q^{-1}.
\end{equation}
Put $k=a^{-1}u^{-1}$. Since $b=kp$ and $c=ku^2q$,
$$1=[b,c]=[k,ku^2][p,q],\qquad
[k,ku^2]=(ka^{-1})[u^2,a](ka^{-1})^{-1}.$$
In particular $[p,q]$ belongs to both commuting subgroups and is
central. Removing the conjugation gives
\begin{equation}\label{z}
 z=[p,q]=[u^2,a]^{-1}\quad\text{central in }\pi_1(U).
\end{equation}

\begin{lemma}\label{class}
In the image of either copy of $\pi_1(U)$ in $G$ the commutator
subgroup is central, generated by $A=[u,a]$, and $[p,q]=A^{-2}$.
\end{lemma}
\begin{proof}
The subgroup $N=\gen{u^2,p,q,z}$ is normal in $\pi_1(U)$ by \eqref{z}
and $[N,N]\subset\gen{z}$. By \eqref{subs} it contains all four vertex
meridians. A side face is generated by its normal circle and two lifts
of boundary circles. Up to powers of the normal circle the latter
are conjugates of vertex meridians. Since the normal circle is central
in the face, the image of each side face has central commutator
subgroup.

Now row $3$ identifies $V_3^+$ with $H_2^-$ and row $6$ identifies
$V_0^-$ with $H_3^+$. By Lemma~\ref{cluster}, $a,u$ belong to the same
based face group on $V_3^+$ and likewise on $V_0^-$. Thus $[u,a]$
commutes with $u,a$ in each image. It already commutes with $p,q$.
The lemma follows from \eqref{z}.
\end{proof}

{\it The two triangles.}
Use the basis $(a,u,p,q)$ of $H_1(U)$. Since the commutator subgroup is central, the commutator is bilinear
on the abelianization. By Lemma~\ref{class} the commutator of two words with exponent vectors $v,w'$ is
$A^{\mathcal B(v,w')}$, where
\begin{equation}\label{bracket}
 \mathcal B(v,w')=v_u w'_a-v_a w'_u-2(v_p w'_q-v_q w'_p).
\end{equation}
For a face, take the lifts of circles $0,1$ in this order.
Using \eqref{lift} and \eqref{subs} we get the following table.
For $V_0$ we have $b=-a-u+p$, so $\mathcal B(a,b)=1$.
For $H_0$ we have $r=2u-p$ and $q-c=a-u$, so
$\mathcal B(r,q-c)=2$.
\[
\begin{array}{c|cc|r@{\quad}c|cc|r}
 &\lambda_0&\lambda_1&\mathcal B&&\lambda_0&\lambda_1&\mathcal B\\\hline
 V_0&a&b&1&H_0&r&q-c&2\\
 V_1&b&d&1&H_1&q&p-a&2\\
 V_2&d&c&1&H_2&p&w-b&2\\
 V_3&c&a&1&H_3&w&r-d&2
\end{array}
\]
The three lifts add up to zero. Thus an odd permutation of the
boundary circles changes the sign of the exponent. Reversing both
orientations has no effect, and neither does adding multiples of
the normal circle. It follows that crossing from a vertex to a side
takes $A$ to the power $2\eta$ of the corresponding generator on the
other side, where $\eta$ is the sign of the permutation. Between two
vertices the power is $\eta$. The choice of paths within a copy
does not matter since $A$ is central in its image.

Consider the following two cycles. In the directions indicated we
only have to cross from a vertex to a side or from a vertex to a
vertex.
\[
\begin{array}{c|ccc|r}
 \text{cycle}&\text{first}&\text{second}&\text{third}&\text{product}\\\hline
 C_3=(1,-7,-6)&-2&1&-2&4\\
 C_5=(2,7,-4)&2&1&-2&-4
\end{array}
\]
Both cycles bound disks in $E$. Going around them gives
$$A_+=A_+^4=A_+^{-4}.$$
Thus $A_+^3=A_+^5=1$ and $A_+=1$. Crossing row $6$ backwards takes
$A_-$ to $A_+^{-2}$, so $A_-=1$. This proves that the two images
are abelian.

\section{The proof of Proposition~\ref{ext}}\label{whole}

Let $X,Y$ denote the images in $G$ of $\pi_1(U_+),\pi_1(U_-)$,
respectively. The subgroups $X$ and $Y$ are abelian. We use the
Dehn twist in row $0$ to show that $X=Y$.

{\it The two punctured tori.}
Put
$$x=a_+\in X,\qquad y=r_-\in Y,\qquad f=p_+=c_-\in X\cap Y.$$
Here $f$ is the common fiber of row $0$. On the two punctured tori
the curves $B_+,B_-$ lift to $x,y$ up to powers of $f$, since circle
$0$ faces $H_1^+$ and $V_2^-$, respectively.

We need the map of free groups in \eqref{torusmap}. Up to simultaneous
conjugation it is
\begin{equation}\label{words}
 T_+\longmapsto T_-^{-1},\qquad B_+\longmapsto B_-T_-^{-1}.
\end{equation}
Indeed, reflect the rectangle in Figure~\ref{fig:seam} in a vertical line
and twist about a parallel of $T_-$ near the returning end of $B_-$.
Twisting at the other end gives $T_-^{-1}B_-$, which amounts to
conjugating both words by $T_-^{-1}$. Isotoping the map to match the
marked disks and the area forms also changes the words by a common
conjugation. Choose the path between the basepoints through row $0$
to absorb this conjugation.

If $t_\pm$ are lifts of $T_\pm$, the relations in the circle bundles
therefore give, for some $i,j\in\ZZ$,
\begin{equation}\label{handle}
 t_+=t_-^{-1} f^i,\qquad x=y t_-^{-1} f^j,\qquad
 t_-^{-1}=y^{-1}x f^{-j}
\end{equation}
The loop $t_+$ crosses row $5$ once and is otherwise in $U_+$.
Similarly $t_-$ crosses row $7$ once. Hence
$t_+\in Xh_5^{\pm1}X,\ t_-\in Yh_7^{\pm1}Y$. By \eqref{handle}
there are signs $\sigma,\tau$ such that
\begin{equation}\label{double}
 h_5\in X y^\sigma X,\qquad h_7\in Y x^\tau Y.
\end{equation}

{\it A fourth generator.}
Conjugation by $h_5$ takes $x$ to $b_+^{-1}$ and conjugation by $h_7$
takes $y$ to $q_-^{-1}$. Write $h_5=x_1y^\sigma x_2$ as in \eqref{double}. Since $X$ is
abelian, $x_2$ commutes with $x$ and $x_1$ commutes with $b_+^{-1}$.
Thus we can cancel both factors. Similarly for $h_7$.
We get
$$y^\sigma x y^{-\sigma}=b_+^{-1},\qquad
x^\tau y x^{-\tau}=q_-^{-1}.$$
Computing the same commutator in two ways gives
\begin{equation}\label{shared}
 D_0=[y^\sigma,x^\tau]=(x b_+)^{-\tau}=(y q_-)^{\sigma}.
\end{equation}
Thus $D_0$ belongs to both $X$ and $Y$, so it commutes with $h_5,h_7$.

The image of $H_1(F)$ in $H_1(U)$ for a face $F$ has rank three.
For each face in rows $5$ and $7$ the expression for $D_0$ in
\eqref{shared} gives the missing fourth generator. To check this
use additive notation in the basis $(a,b,c,u)$ of $H_1(U)$, so that
\begin{equation}\label{lattice}
 d=-a-b-c,\quad p=u+a+b,\quad r=u+c+d,\quad
 q=-u+a+c,\quad w=-u+b+d.
\end{equation}
The last column gives the determinant of the four indicated vectors.
\begin{center}
\begin{tabular}{cccc}
\toprule Face & Three face classes & $D_0$ up to sign & Determinant\\\midrule
$H_1^+$&$a,p,q$&$a+b$&$-1$\\
$H_2^+$&$b,p,w$&$a+b$&$-1$\\
$V_2^-$&$r,c,d$&$r+q$&$-1$\\
$V_3^-$&$q,a,c$&$r+q$&$1$\\\bottomrule
\end{tabular}
\end{center}
For instance $a,p,q,a+b$ give $b$, then $u=p-a-b$ and $c=q+u-a$.
Since $h_5,h_7$ identify the respective face groups and fix $D_0$,
we have
\begin{equation}\label{self}
 h_5 X h_5^{-1}=X,\qquad h_7Yh_7^{-1}=Y.
\end{equation}

{\it The other identifications.}
We claim that $h_4Xh_4^{-1}=Y$. We use the two triangles in
Figure~\ref{fig:group}. Note that either inclusion is independent
of the choice of paths, since $h_4$ can be replaced by $y'h_4x'$
with $x'\in X,\ y'\in Y$.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.10cm,y=1cm,thick,>=stealth,
  vertex/.style={circle,fill=soft,draw=teal,inner sep=2pt,minimum size=19pt},
  row/.style={fill=white,inner sep=1.6pt,font=\small}]
\node[vertex] (P) at (0,1.3) {$+$};
\node[vertex] (N) at (0,-1.3) {$-$};
\node[vertex] (L) at (-3.6,0) {$-$};
\node[vertex] (R) at (3.6,0) {$+$};
\draw[->,ink] (P)--node[row]{$2$}(L);
\draw[->,teal,very thick] (L)--node[row]{$7$}(N);
\draw[->,ink] (N)--node[row]{$-4$}(P);
\draw[->,teal,very thick] (P)--node[row]{$-5$}(R);
\draw[->,ink] (R)--node[row]{$3$}(N);
\node[ink] at (-1.32,0){$C_5$};
\node[ink] at (1.32,0){$C_6$};
\end{tikzpicture}
\caption{The two triangles containing edge $4$. We use $C_5$ for one inclusion and $C_6$ for the other.}
\label{fig:group}
\end{figure}

For $C_5=(2,7,-4)$ choose the paths so that $h_4=h_7h_2$. By
\eqref{self}
$$h_4^{-1}Yh_4=h_2^{-1}Yh_2.$$
The left side contains the image of $H_0^+$ and the right side the
image of $V_2^+$. Together these give $r,q,c,d$. They generate $X$
since $u=r-c-d,\ a=q+u-c,\ b=-a-c-d$. Thus $h_4Xh_4^{-1}\subset Y$.

For $C_6=(3,-4,-5)$ take $h_3=h_4h_5$. Then
$$h_3Xh_3^{-1}=h_4Xh_4^{-1}.$$
These groups contain the images of $H_2^-$ and $V_1^-$, respectively.
Together they give $b,w,p,d$, which generate $Y$ since
$u=b+d-w,\ a=p-u-b,\ c=-a-b-d$. This proves the other inclusion.

These same two triangles give $h_iXh_i^{-1}=Y$ for $i=2,3$.
Now use $C_4=(2,-4,3,-6)$ to get the equality for $i=6$ and
$C_3=(1,-7,-6)$ to get it for $i=1$. Indeed the composition of the
conjugations around each disk is the identity for suitable paths.

Finally $C_1=(0,-3,1,-2)$ expresses the path across row $0$ at the
remaining boundary circle in terms of the other paths. Our chosen
path through row $0$ can differ from this one by paths in the two
circle bundles over punctured tori. These involve only paths in the
two copies and crossings of rows $5$ and $7$, which preserve the
respective groups by \eqref{self}. Thus $X=Y$ with our basepoints,
and this common subgroup is normal in $G$.

Let $g_i$ be the image of $h_i$ in $G/X$, with $g_0=1$. By
\eqref{handle} both $t_\pm$ become trivial, so $g_5=g_7=1$. The five
disks give
\[
\begin{array}{c|l}
 C_3&g_1=g_6\\
 C_5&g_2=g_4\\
 C_6&g_3=g_4\\
 C_4&g_6^{-1}g_3g_4^{-1}g_2=1,\quad\text{so }g_6=g_3\\
 C_1&g_2^{-1}g_1g_3^{-1}=1 .
\end{array}
\]
The last equation makes the common value trivial. Hence $G=X$ is
abelian.

{\it Computing $H_1(E;\ZZ)$.}
In the abelianization the first two equations of \eqref{handle}
eliminate the generators for rows $7$ and $5$ with coefficients
$\pm1$. For the other five generators in the order $1,2,3,4,6$,
the coefficients in the disk relations are
\begin{equation}\label{transmatrix}
\begin{array}{c|rrrrr}
 C_3&1&0&0&0&-1\\
 C_5&0&1&0&-1&0\\
 C_6&0&0&1&-1&0\\
 C_4&0&1&1&-1&-1\\
 C_1&1&-1&-1&0&0
\end{array}
\end{equation}
Write $R_i$ for row $i$. Replacing the last two rows by
$R_4-R_2-R_3$ and $R_5-R_1+R_2+R_3$ reduces the determinant to
$\det\sm{1}{-1}{-2}{1}=-1$. Thus the five relations eliminate the
five generators without
imposing any further relations on the meridians. This leaves two
copies of \eqref{div}, the fiber and boundary identifications in
rows $1$ through $7$, and the fiber identification in row $0$.
In the trivialization of Section~\ref{model} the boundary of the
punctured torus represents a commutator, so it adds no relation.

Write $v_i,h_i,\delta_i$ for meridians in $U_+$ and $V_i,H_i,\Delta_i$
for those in $U_-$. Row $5$ gives $h_1=-h_2$, hence $h_3=-h_0$.
The other identifications of normal circles between copies give
$$(H_0,H_1,H_2,H_3)=(v_0,v_1,v_3,v_2),\qquad V_1=h_0,\quad V_0=h_3.$$
Circle $0$ of row $1$ gives
$$h_2+V_0=H_1=v_1=h_2+h_3-\delta_0,$$
so $\delta_0=0$. Hence $H_0=H_3=0$ and $H_1=-H_2=h_2-h_0$.
Now $V_0=H_1+H_2+\Delta_0$ gives $\Delta_0=-h_0$ and
$V_1=H_2+H_3-\Delta_0=h_0$ gives $H_2=0$. Thus $h_2=h_0$ and
$h_0$ generates.

To see that $h_0$ has infinite order we define $\chi\colon G\to\ZZ$
by sending $h_0$ to $1$. The values on the meridians are
\begin{equation}\label{values}
\begin{array}{c|rrrr|rrrr|rr}
 &V_0&V_1&V_2&V_3&H_0&H_1&H_2&H_3&\Delta_0&\Delta_1\\\hline
 +&0&0&0&0&1&-1&1&-1&0&0\\
 -&-1&1&-1&1&0&0&0&0&-1&1
\end{array}
\end{equation}
For the normal circles $m,m'$ and corresponding lifts $l,l'$,
\eqref{M} gives $m=-sm'$ and $l_i=sl'_i+j_i m'$. Here are their values.
\begin{center}\small
\begin{tabular}{crrcc}
\toprule Row & $m$ & $m'$ & Source lifts $l$ & Permuted target lifts $l'$\\\midrule
0&0&0&$(*,*,0)$&$(*,*,0)$\\
1&0&0&$(1,-1,0)$&$(-1,1,0)$\\
2&0&0&$(-1,1,0)$&$(1,-1,0)$\\
3&0&0&$(1,-1,0)$&$(-1,1,0)$\\
4&1&1&$(0,-1,1)$&$(0,0,0)$\\
5&$-1$&1&$(0,1,-1)$&$(1,0,-1)$\\
6&$-1$&$-1$&$(0,1,-1)$&$(0,0,0)$\\
7&$-1$&1&$(0,0,0)$&$(0,0,0)$\\\bottomrule
\end{tabular}
\end{center}
Thus all relations hold, so $\chi$ is an isomorphism. In particular
$\chi(-\mu_{H_3^+})=1$. This proves Proposition~\ref{ext}.

\section{The surgery}\label{fill}

Since a longitude generates $\pi_1(E)$, we can prescribe the image of
the new meridian by adding a multiple of this longitude.

Use the coordinates in \eqref{cot} near $C_2$. Choose
$\ell=-\mu_{H_3^+}$ and $\mu_{H_1^+}$ as the two angular directions.
They form an integral basis since this is an ordinary double point.
Make the dual change in $p$ and take a round disk in these coordinates.
Let $s_0$ go counterclockwise around its boundary at fixed angles.
Write $k=\chi(i_*s_0)$, where $i\colon\partial E\to E$ is the inclusion.
For $n\geq1$ attach $T^2\times D^2$ with meridian
\begin{equation}\label{slope}
s_0+(n-k)\ell.
\end{equation}
The point is that $s_0-k\ell$ is nullhomotopic in $E$ by
Proposition~\ref{ext}. We can do the surgery for every integer
coefficient, so we do not need to compute $k$.

Here is the local formula for Luttinger surgery \cite{Lut,ADK}. Put $m=n-k$
and take an annulus $a<|p|<b$ with $0<a<b$. Let $F$ be a smooth
function equal to one for $p_1<-a/2$ and zero for $p_1>a/2$.
Keep $p_1,p_2,q_2$ fixed and put
\begin{equation}\label{surgery}
 q_1'=\begin{cases}
 q_1+2\pi m F(p_1)&p_2>0,\\
 q_1&p_2\leq0 .
 \end{cases}
\end{equation}
The two formulas agree near $p_2=0$ modulo $2\pi$, and the extra term
in the form is $2\pi m F'(p_1)dp_1\wedge dp_1=0$. On the upper
semicircle $p_1$ goes from right to left, so $q_1$ gains $m$ turns.
This gives \eqref{slope}.

Call the resulting symplectic manifold $(X_n,\omega_n)$. The
meridian maps to $n$ times the generator of $\pi_1(E)$. Hence
$$\pi_1(X_n)=\pi_1(E)/\gen{i_*(s_0+(n-k)\ell)}=\ZZ/n.$$
In particular $X_1$ is simply connected.
$$ e(X_n)=2e(U)=4,\qquad b_1(X_n)=0,\qquad b_2(X_n)=2.$$

\section{The intersection form}\label{odd}

We return to the conic $C$ and the line $L$. In each copy of $U$
these give two spheres with four holes. The identifications at the
marked points give two closed symplectic surfaces
$$P=C_+\cup(-L_-),\qquad R=L_+\cup(-C_-).$$
The signs come from the form $-\Omega$ on $U_-$. For $P$ rows $0$
through $3$ join the two pieces. For $R$ rows $4$ and $6$ join the
pieces, and rows $5$ and $7$ each join two boundary circles of the
same piece. Thus both surfaces are connected of genus three.

The pencils of Section~\ref{model} give disjoint parallel copies of
$C$ and of $L$ by varying the parameters slightly. Near a marked point
these copies are graphs over the normal disk to the divisor. Their
displacements from the center in the marked disk have winding zero,
since the graphs extend over the disk and miss its center. The gluing
map on the marked disk is constant in the angular variable. We can
therefore join the parallel copies by nonzero sections over the
gluing annuli. This proves that both normal bundles are trivial.
The two intersections in each copy are positive, since on $U_-$ both
surface orientations reverse. Each piece has area two and the surgery
misses the surfaces. We conclude that
\begin{equation}\label{PR}
 P^2=R^2=0,\qquad P\cdot R=4,\qquad
 \int_P\omega_n=\int_R\omega_n=4 .
\end{equation}
In particular $P,R$ form a rational basis and $\sign(X_n)=0$.
They span a sublattice of index four in the integral lattice modulo
torsion. To determine parity we need one more integral class.

\begin{lemma}
There is a class $w\in H_2(X_n;\ZZ)$ with $w\cdot P=1$ and
$w\cdot R=2$.
\end{lemma}
\begin{proof}
Let $M=X_n\setminus(P\cup R)$. The exact sequence of the pair gives
\[
 H_2(X_n;\ZZ)\xrightarrow{\ (\,\cdot P,\,\cdot R)\ }\ZZ^2
 \xrightarrow{\ \partial\ } H_1(M;\ZZ),\qquad
 \partial(i,j)=i\mu_P+j\mu_R.
\]
Here $\mu_P,\mu_R$ are meridians. To identify the relative group with
$\ZZ^2$, first delete the four intersection points. This does not
change relative homology in degree two, by excision at the four
points. Now apply the Thom isomorphism to the two disjoint punctured
surfaces. Thus it suffices to prove $\mu_P+2\mu_R=0$ in $H_1(M;\ZZ)$.

In the two copies of $Z$ take
$$ W_+=h-e_0-e_1,\qquad W_-=-h+e_1.$$
For $W_+$ push $H_2$ off itself by a generic normal section. For $W_-$
take the proper transform of a general line through $p_1$ with the
opposite orientation. Perturb both surfaces to be transverse to the
curves and to miss their intersection points. The intersection numbers
are
\begin{center}\small
\begin{tabular}{c|rrrr|rrrr|rr|rr}
\toprule
 & $V_0$&$V_1$&$V_2$&$V_3$&$H_0$&$H_1$&$H_2$&$H_3$&$\Delta_0$&$\Delta_1$&$P$&$R$\\\midrule
$W_+$&1&1&0&0&1&0&$-1$&0&0&0&0&1\\
$W_-$&0&$-1$&0&0&$-1$&$-1$&0&0&$-1$&0&1&1\\\bottomrule
\end{tabular}
\end{center}
The last two entries in the second row are intersections with $-L,-C$.
Puncture the two surfaces at all these intersections. Their boundaries
give the following relation in $H_1(M;\ZZ)$, using the meridian notation
of Section~\ref{whole}.
\[
 \mu_P+2\mu_R+
 \underbrace{v_0+v_1+h_0-h_2-V_1-H_0-H_1-\Delta_0}_{\displaystyle B}=0
 \quad\text{in }H_1(M;\ZZ).
\]
We can make the deleted neighborhoods small enough to keep both
punctured surfaces in the two copies of the complement.

The normal identifications give $v_0=H_0,\ v_1=H_1,\ h_0=V_1$.
These relations hold in $M$ since we can move the normal circles along
paths missing the marked points. Thus $B=-h_2-\Delta_0$. Finally
circle $0$ in rows $1$ and $6$ gives
\begin{equation}\label{two}
 h_2+V_0=H_1\quad(\text{row }1),\qquad
 v_1+\Delta_0=V_0\quad(\text{row }6).
\end{equation}
For example in row $6$ the source lift is $v_1$ and the target lift
is $\Delta_0-V_0$. The winding is zero and $s=-1$. Both relations
hold on tori away from the marked points and the surgery. It follows
that $B=0$, as desired.
\end{proof}

{\it Proof of Theorem~\ref{main}.}
In the rational basis $P,R$ we have
$$ w=\tfrac12P+\tfrac14R,\qquad w^2=1.$$
Thus $w$ and $P-w$ are orthogonal with squares $1$ and $-1$.
The intersection matrix has determinant $-1$, so these classes give
an integral basis modulo torsion.

By adjunction $K_{\omega_n}\cdot P=K_{\omega_n}\cdot R=4$.
By \eqref{PR} these are also the evaluations of $[\omega_n]$ and
$\PD(P+R)$. Hence
$$K_{\omega_n}=[\omega_n]=\PD(P+R)\quad\hbox{in }H^2(X_n;\RR),
\qquad K_{\omega_n}^2=8.$$
For $n=1$ the equality with $\PD(P+R)$ holds integrally since
$H^2(X_1;\ZZ)$ is torsion free.

A symplectic sphere of square $-1$ would have canonical pairing $-1$
by adjunction and positive area. This proves minimality.

Freedman's theorem \cite{Freedman} gives the homeomorphism.
Since $c_1\cdot[\omega_1]=-8$ and $c_1^2=8$, Taubes's theorem
\cite{T1,T2} (see \cite[Theorem~4.2]{KT}) gives a nonzero
small-perturbation Seiberg--Witten invariant. However, these invariants
vanish for $\CP^2$ blown up once.\hfill$\square$

{\it Proof of Theorem~\ref{infinitesmooth}.}
Put $\lambda=s_0-k\ell$ and $\mu=\lambda+\ell$, the meridian of $X_1$.
Let $Y_m$ be the filling of $E$ with meridian $\mu+m\lambda$.
Each slope maps to a generator of $\pi_1(E)$, so $Y_m$ is simply
connected. Its Euler characteristic is four, and the calculation with
$P,R,w$ above gives the same odd intersection form. Thus each $Y_m$
is homeomorphic to $X_1$ by \cite{Freedman}.

The filling $Z$ with meridian $\lambda$ is symplectic by \eqref{surgery}
with $n=0$. It has $b_1=1$ and signature zero by additivity, so $b_2^+=2$.
Its core torus $T$ is Lagrangian and primitive, since $\lambda$ bounds
in $E$. Write $K$ for the canonical class of $Z$. The classes
$K+2j\PD[T]$ all have the same symplectic pairing. Since $K\cdot P=4$
and $T\cdot P=0$, Taubes's theorems \cite{T1,T2} give
$$\sum_{j\in\ZZ} SW_Z(K+2j\PD[T])=SW_Z(K)=\pm1.$$
Let $K_m$ be the unique extension of $K|_E$ as a characteristic class
on $Y_m$. In the small-perturbation chambers determined by $P+R$,
the Morgan--Mrowka--Szab\'o formula \cite[Theorem~1.1]{MMS} gives
$$SW_{Y_m}(K_m)=SW_{X_1}(K_{\omega_1})+m\,SW_Z(K).$$
These values are unbounded. Each $K_m$ has square eight, and the odd
form $\langle1\rangle\oplus\langle-1\rangle$ has only four classes of
that square. Hence infinitely many diffeomorphism types occur.\hfill$\square$


\begin{thebibliography}{99}
\raggedright

\bibitem{Ak2} S. Akbulut,
\href{https://doi.org/10.1016/j.aim.2015.01.003}{\emph{The Akhmedov--Park exotic $\CP^2\#2\overline{\CP}^2$}},
Adv. Math. \textbf{274} (2015), 948--967.

\bibitem{Ak3} S. Akbulut,
\href{https://doi.org/10.1016/j.aim.2015.01.002}{\emph{The Akhmedov--Park exotic $\CP^2\#3\overline{\CP}^2$}},
Adv. Math. \textbf{274} (2015), 928--947.

\bibitem{Akh} A. Akhmedov,
\emph{Construction of new symplectic cohomology $S^2\times S^2$},
\href{https://arxiv.org/abs/math/0611128}{arXiv:math/0611128} (2006).

\bibitem{ABBKP} A. Akhmedov, S. Baldridge, R. \.Inan\c{c} Baykur, P. Kirk and B. D. Park,
\href{https://doi.org/10.4171/JEMS/192}{\emph{Simply connected minimal symplectic $4$-manifolds with signature less than $-1$}},
J. Eur. Math. Soc. \textbf{12} (2010), 133--161.

\bibitem{AP3} A. Akhmedov and B. D. Park,
\href{https://doi.org/10.1007/s00222-008-0118-x}{\emph{Exotic smooth structures on small $4$-manifolds}},
Invent. Math. \textbf{173} (2008), 209--223.

\bibitem{AP24} A. Akhmedov and B. D. Park,
\href{https://doi.org/10.1007/s00222-010-0254-y}{\emph{Exotic smooth structures on small $4$-manifolds with odd signatures}},
Invent. Math. \textbf{181} (2010), 577--603.

\bibitem{AP26} A. Akhmedov and B. D. Park,
\href{https://arxiv.org/abs/2612.08655v2}{\emph{Homotopy four-spheres, projective planes, and circle surgery}},
arXiv:2612.08655v2 (2026).

\bibitem{AP} A. Akhmedov and B. D. Park,
\href{https://doi.org/10.4310/MRL.2010.v17.n3.a8}{\emph{Geography of simply connected spin symplectic $4$-manifolds}},
Math. Res. Lett. \textbf{17} (2010), 483--492.

\bibitem{ABP} A. Akhmedov, R. \.Inan\c{c} Baykur and B. D. Park,
\href{https://doi.org/10.1112/jtopol/jtn004}{\emph{Constructing infinitely many smooth structures on small $4$-manifolds}},
J. Topol. \textbf{1} (2008), 409--428.

\bibitem{APSpinII} A. Akhmedov and B. D. Park,
\href{https://doi.org/10.1016/j.crma.2019.02.002}{\emph{Geography of simply connected spin symplectic $4$-manifolds, II}},
C. R. Math. Acad. Sci. Paris \textbf{357} (2019), 296--298.

\bibitem{APS} A. Akhmedov, B. D. Park and S. Sakall\i,
\href{https://doi.org/10.1093/qmath/haad002}{\emph{Exotic smooth structures on connected sums of $S^2\times S^2$}},
Q. J. Math. \textbf{74} (2023), 799--809.

\bibitem{ASY} A. Akhmedov, S. Sakall\i\ and S.-K. Yeung,
\href{https://doi.org/10.11650/tjm/230905}{\emph{Complex ball quotients and new symplectic $4$-manifolds with nonnegative signatures}},
Taiwanese J. Math. \textbf{28} (2024), 29--53.

\bibitem{APY} A. Akhmedov, B. D. Park and S.-K. Yeung,
\href{https://arxiv.org/abs/2612.04852}{\emph{Symplectic configurations on Dolgachev surfaces and exotic four-manifolds}},
arXiv:2612.04852 (2026).

\bibitem{AC} L. Alp\"oge and Claude (Anthropic),
\emph{ExoticFourSphere}, Lean source archive and accompanying outline,
December 2026. \url{https://github.com/manolesc/ExoticFourSphere}.

\bibitem{ADK} D. Auroux, S. K. Donaldson and L. Katzarkov,
\href{https://arxiv.org/abs/math/0206005}{\emph{Luttinger surgery along Lagrangian tori and non-isotopy for singular symplectic plane curves}},
Math. Ann. \textbf{326} (2003), 185--203.

\bibitem{Bar} R. Barlow,
\href{https://doi.org/10.1007/BF01388974}{\emph{A simply connected surface of general type with $p_g=0$}},
Invent. Math. \textbf{79} (1985), 293--301.

\bibitem{BK3} S. Baldridge and P. Kirk,
\href{https://doi.org/10.2140/gt.2008.12.919}{\emph{A symplectic manifold homeomorphic but not diffeomorphic to $\CP^2\#3\overline{\CP}^2$}},
Geom. Topol. \textbf{12} (2008), 919--940.

\bibitem{BK} S. Baldridge and P. Kirk,
\href{https://doi.org/10.4310/jdg/1246888487}{\emph{Constructions of small symplectic $4$-manifolds using Luttinger surgery}},
J. Differential Geom. \textbf{82} (2009), 317--361.

\bibitem{BK26} S. Baldridge and P. Kirk,
\href{https://arxiv.org/abs/2612.00541}{\emph{A symplectic genus $2$ surface in an exotic $\CP^2\#2\overline{\CP}^2$ with simply connected complement}},
arXiv:2612.00541 (2026).

\bibitem{Bau1} S. Bauer,
\emph{Some nonreduced moduli of bundles and Donaldson invariants for Dolgachev surfaces},
J. Reine Angew. Math. \textbf{424} (1992), 149--180.

\bibitem{Bau2} S. Bauer,
\emph{Diffeomorphism types of elliptic surfaces with $p_g=1$},
J. Reine Angew. Math. \textbf{451} (1994), 89--148.

\bibitem{Bau3} S. Bauer,
\emph{The diffeomorphism classification of non-simply connected Dolgachev surfaces},
J. Reine Angew. Math. \textbf{442} (1993), 149--162.

\bibitem{BP} S. Bauer and V. Pidstrigatch,
\href{https://arxiv.org/abs/alg-geom/9311008}{\emph{Spin polynomial invariants for Dolgachev surfaces}},
Israel Math. Conf. Proc., vol.~9, Bar-Ilan Univ., Ramat Gan, 1996, 49--73.

\bibitem{Bay} R. \.Inan\c{c} Baykur,
\href{https://arxiv.org/abs/2611.39081}{\emph{Small exotic $4$-manifolds with signature zero}},
arXiv:2611.39081 (2026).

\bibitem{BayNS} R. \.Inan\c{c} Baykur,
\href{https://doi.org/10.2140/pjm.2009.240.201}{\emph{Topology of broken Lefschetz fibrations and near-symplectic four-manifolds}},
Pacific J. Math. \textbf{240} (2009), 201--230.

\bibitem{BHL} R. \.Inan\c{c} Baykur and N. Hamada,
\href{https://doi.org/10.4171/JEMS/1326}{\emph{Lefschetz fibrations with arbitrary signature}},
J. Eur. Math. Soc. \textbf{26} (2024), 2837--2895.

\bibitem{BH} R. \.Inan\c{c} Baykur and N. Hamada,
\href{https://arxiv.org/abs/2305.10908}{\emph{Exotic $4$-manifolds with signature zero}},
Selecta Math. (N.S.) \textbf{32} (2026), Paper No.~74.

\bibitem{Dol} I. V. Dolgachev,
\href{https://www.mathnet.ru/eng/dan32539}{\emph{On the Severi hypothesis concerning simply connected algebraic surfaces}},
Dokl. Akad. Nauk SSSR \textbf{170} (1966), 249--252.

\bibitem{Don} S. K. Donaldson,
\href{https://doi.org/10.4310/jdg/1214441179}{\emph{Irrationality and the $h$-cobordism conjecture}},
J. Differential Geom. \textbf{26} (1987), 141--168.

\bibitem{DonPol} S. K. Donaldson,
\href{https://doi.org/10.1016/0040-9383(90)90001-Z}{\emph{Polynomial invariants for smooth four-manifolds}},
Topology \textbf{29} (1990), 257--315.

\bibitem{DK} S. K. Donaldson and P. B. Kronheimer,
\href{https://doi.org/10.1093/oso/9780198535539.001.0001}{\emph{The Geometry of Four-Manifolds}},
Oxford Mathematical Monographs, Clarendon Press, Oxford, 1990.

\bibitem{TMZ} M. Farajzadeh Tehrani, M. McLean and A. Zinger,
\href{https://arxiv.org/abs/1410.2573}{\emph{The smoothability of normal crossings symplectic varieties}},
arXiv:1410.2573.

\bibitem{FPS} R. Fintushel, B. D. Park and R. J. Stern,
\href{https://doi.org/10.2140/agt.2007.7.2103}{\emph{Reverse engineering small $4$-manifolds}},
Algebr. Geom. Topol. \textbf{7} (2007), 2103--2116.

\bibitem{FS} R. Fintushel and R. J. Stern,
\href{https://doi.org/10.4310/jdg/1214459932}{\emph{Rational blowdowns of smooth $4$-manifolds}},
J. Differential Geom. \textbf{46} (1997), 181--235.

\bibitem{FSK} R. Fintushel and R. J. Stern,
\href{https://doi.org/10.1007/s002220050268}{\emph{Knots, links, and $4$-manifolds}},
Invent. Math. \textbf{134} (1998), 363--400.

\bibitem{FSD} R. Fintushel and R. J. Stern,
\href{https://doi.org/10.1090/S0894-0347-05-00500-X}{\emph{Double node neighborhoods and families of simply connected $4$-manifolds with $b^+=1$}},
J. Amer. Math. Soc. \textbf{19} (2006), 171--180.

\bibitem{FSP} R. Fintushel and R. J. Stern,
\href{https://arxiv.org/abs/1004.3049}{\emph{Pinwheels and nullhomologous surgery on $4$-manifolds with $b^+=1$}},
Algebr. Geom. Topol. \textbf{11} (2011), 1649--1699.

\bibitem{Freedman} M. H. Freedman,
\href{https://doi.org/10.4310/jdg/1214437136}{\emph{The topology of four-dimensional manifolds}},
J. Differential Geom. \textbf{17} (1982), 357--453.

\bibitem{FM1} R. Friedman and J. W. Morgan,
\href{https://doi.org/10.4310/jdg/1214441784}{\emph{On the diffeomorphism types of certain algebraic surfaces. I}},
J. Differential Geom. \textbf{27} (1988), 297--369.

\bibitem{FM2} R. Friedman and J. W. Morgan,
\href{https://doi.org/10.4310/jdg/1214442001}{\emph{On the diffeomorphism types of certain algebraic surfaces. II}},
J. Differential Geom. \textbf{27} (1988), 371--398.

\bibitem{FM3} R. Friedman and J. W. Morgan,
\href{https://doi.org/10.1007/978-3-662-03028-8}{\emph{Smooth Four-Manifolds and Complex Surfaces}},
Ergebnisse der Mathematik und ihrer Grenzgebiete, 3. Folge, vol.~27, Springer, 1994.

\bibitem{Fri} R. Friedman,
\href{https://doi.org/10.2307/2152883}{\emph{Vector bundles and $SO(3)$-invariants for elliptic surfaces}},
J. Amer. Math. Soc. \textbf{8} (1995), 29--139.

\bibitem{Gompf} R. E. Gompf,
\href{https://doi.org/10.2307/2118554}{\emph{A new construction of symplectic manifolds}},
Ann. of Math. (2) \textbf{142} (1995), 527--595.

\bibitem{Gotay} M. J. Gotay,
\href{https://doi.org/10.1090/S0002-9939-1982-0633290-X}{\emph{On coisotropic imbeddings of presymplectic manifolds}},
Proc. Amer. Math. Soc. \textbf{84} (1982), 111--114.

\bibitem{HK} M. J. D. Hamilton and D. Kotschick,
\href{https://doi.org/10.1155/IMRN/2006/35032}{\emph{Minimality and irreducibility of symplectic four-manifolds}},
Int. Math. Res. Not. \textbf{2006}, Art. ID 35032, 13 pp.

\bibitem{Kar} Y. Karshon,
\href{https://arxiv.org/abs/2011.04015}{\emph{Functoriality for symplectic and contact cutting, and equivariant radial-squared blowups}},
arXiv:2011.04015.

\bibitem{Kir} P. Kirk,
\href{https://arxiv.org/abs/2608.21997}{\emph{On the fundamental group calculation associated to reverse-engineering an exotic $\CP^2\#3\overline{\CP}^2$ and $\CP^2\#2\overline{\CP}^2$}},
arXiv:2608.21997 (2026).

\bibitem{Kots} D. Kotschick,
\href{https://doi.org/10.1007/BF01393892}{\emph{On manifolds homeomorphic to $\CP^2\#8\overline{\CP}^2$}},
Invent. Math. \textbf{95} (1989), 591--600.

\bibitem{Kot2} D. Kotschick,
\href{https://doi.org/10.1112/plms/s3-63.2.426}{\emph{$SO(3)$-invariants for $4$-manifolds with $b_2^+=1$}},
Proc. London Math. Soc. (3) \textbf{63} (1991), 426--448.

\bibitem{KT} P. B. Kronheimer,
\href{https://people.math.harvard.edu/~kronheim/jdg96.pdf}{\emph{Embedded surfaces and gauge theory in three and four dimensions}},
Surveys in Differential Geometry, vol.~III, International Press (1998), 243--298.

\bibitem{K} P. B. Kronheimer,
\emph{A symplectic homotopy $S^2\times S^2$ and surgeries on its fixed torus},
\href{https://hexagonmath.org/2612.00992v1}{Hexagon preprint 2612.00992v1}, December 2026.

\bibitem{LP} T. Lidman and L. Piccirillo,
\href{https://arxiv.org/abs/2505.14387}{\emph{Distinguishing closed $4$-manifolds by slicing}},
arXiv:2505.14387 (2025).

\bibitem{Lis} P. Lisca,
\href{https://geodesic.mathdoc.fr/item/MAN_1994__299_4_165227/}{\emph{On the Donaldson polynomials of elliptic surfaces}},
Math. Ann. \textbf{299} (1994), 629--640.

\bibitem{Lut} K. M. Luttinger, \emph{Lagrangian tori in $\RR^4$},
J. Differential Geom. \textbf{42} (1995), 220--228.

\bibitem{Man} C. Manolescu,
\href{https://doi.org/10.1137/25M1806703}{\emph{From knots to four-manifolds}},
Proceedings of the International Congress of Mathematicians 2026, vol.~2, 154--179.

\bibitem{MN} C. Manolescu and I. Neithalath,
\href{https://doi.org/10.1515/crelle-2022-0021}{\emph{Skein lasagna modules for $2$-handlebodies}},
J. Reine Angew. Math. \textbf{788} (2022), 37--76.

\bibitem{MaWW} C. Manolescu, K. Walker and P. Wedrich,
\href{https://doi.org/10.1016/j.aim.2023.109071}{\emph{Skein lasagna modules and handle decompositions}},
Adv. Math. \textbf{425} (2023), Paper No.~109071.

\bibitem{MS} D. McDuff and M. Symington,
\href{https://arxiv.org/abs/dg-ga/9602002}{\emph{Associativity properties of the symplectic sum}},
Math. Res. Lett. \textbf{3} (1996), 591--608.

\bibitem{Mor} J. W. Morgan,
\href{https://www.jstor.org/stable/j.ctt7ztfpc}{\emph{The Seiberg--Witten equations and applications to the topology of smooth four-manifolds}},
Mathematical Notes, vol.~44, Princeton University Press, 1996.

\bibitem{MM} J. W. Morgan and T. S. Mrowka,
\href{https://doi.org/10.1155/S1073792893000194}{\emph{On the diffeomorphism classification of regular elliptic surfaces}},
Internat. Math. Res. Notices (1993), no.~6, 183--184.

\bibitem{MO} J. W. Morgan and K. G. O'Grady,
\href{https://doi.org/10.1007/BFb0086765}{\emph{Differential Topology of Complex Surfaces: Elliptic Surfaces with $p_g=1$: Smooth Classification}},
with the collaboration of M. Niss, Lecture Notes in Mathematics, vol.~1545, Springer, 1993.

\bibitem{MMS} J. W. Morgan, T. S. Mrowka and Z. Szab\'o,
\href{https://doi.org/10.4310/MRL.1997.v4.n6.a11}{\emph{Product formulas along $T^3$ for Seiberg--Witten invariants}},
Math. Res. Lett. \textbf{4} (1997), 915--929.

\bibitem{MWW} S. Morrison, K. Walker and P. Wedrich,
\href{https://doi.org/10.2140/gt.2022.26.3367}{\emph{Invariants of $4$-manifolds from Khovanov--Rozansky link homology}},
Geom. Topol. \textbf{26} (2022), 3367--3420.

\bibitem{MWW2} S. Morrison, K. Walker and P. Wedrich,
\href{https://arxiv.org/abs/2401.06600}{\emph{Invariants of surfaces in smooth $4$-manifolds from link homology}},
arXiv:2401.06600 (2024).

\bibitem{Moser} J. Moser,
\href{https://doi.org/10.1090/S0002-9947-1965-0182927-5}{\emph{On the volume elements on a manifold}},
Trans. Amer. Math. Soc. \textbf{120} (1965), 286--294.

\bibitem{OV} C. Okonek and A. Van de Ven,
\href{https://doi.org/10.1007/BF01393893}{\emph{$\Gamma$-type-invariants associated to $\mathrm{PU}(2)$-bundles and the differentiable structure of Barlow's surface}},
Invent. Math. \textbf{95} (1989), 601--614.

\bibitem{OV2} C. Okonek and A. Van de Ven,
\href{https://doi.org/10.1007/BF01389075}{\emph{Stable bundles and differentiable structures on certain elliptic surfaces}},
Invent. Math. \textbf{86} (1986), 357--370.

\bibitem{OAI} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Exotic-four-spheres-detected-by-Khovanov-homology-December-4-2026/paper.pdf}{\emph{Exotic four-spheres detected by Khovanov homology}},
OpenAI Math Release preprint, December 4, 2026.

\bibitem{PS} B. D. Park and Z. Szab\'o,
\emph{The geography problem for irreducible spin four-manifolds},
Trans. Amer. Math. Soc. \textbf{352} (2000), 3639--3650.

\bibitem{JPGeo} J. Park,
\emph{The geography of irreducible $4$-manifolds},
Proc. Amer. Math. Soc. \textbf{126} (1998), 2493--2503.

\bibitem{JPSpin} J. Park,
\emph{The geography of spin symplectic $4$-manifolds},
Math. Z. \textbf{240} (2002), 405--421.

\bibitem{JP7} J. Park,
\href{https://doi.org/10.1007/s00222-004-0404-1}{\emph{Simply connected symplectic $4$-manifolds with $b_2^+=1$ and $c_1^2=2$}},
Invent. Math. \textbf{159} (2005), 657--667.

\bibitem{PSS5} J. Park, A. I. Stipsicz and Z. Szab\'o,
\href{https://doi.org/10.4310/MRL.2005.v12.n5.a7}{\emph{Exotic smooth structures on $\CP^2\#5\overline{\CP}^2$}},
Math. Res. Lett. \textbf{12} (2005), 701--712.

\bibitem{RW} Q. Ren and M. Willis,
\href{https://annals.math.princeton.edu/articles/22895}{\emph{Khovanov homology and exotic $4$-manifolds}},
Ann. of Math., to appear; arXiv:2402.10452.

\bibitem{SW1} N. Seiberg and E. Witten,
\href{https://doi.org/10.1016/0550-3213(94)90124-4}{\emph{Electric-magnetic duality, monopole condensation, and confinement in $N=2$ supersymmetric Yang--Mills theory}},
Nucl. Phys. B \textbf{426} (1994), 19--52.

\bibitem{SW2} N. Seiberg and E. Witten,
\href{https://doi.org/10.1016/0550-3213(94)90214-3}{\emph{Monopoles, duality and chiral symmetry breaking in $N=2$ supersymmetric QCD}},
Nucl. Phys. B \textbf{431} (1994), 484--550.

\bibitem{Stipsicz} A. I. Stipsicz,
\href{https://journals.tubitak.gov.tr/math/vol23/iss1/8/}{\emph{Simply connected symplectic $4$-manifolds with positive signature}},
Turkish J. Math. \textbf{23} (1999), 145--150.

\bibitem{SS} A. I. Stipsicz and Z. Szab\'o,
\href{https://doi.org/10.1215/S0012-7094-94-07501-7}{\emph{The smooth classification of elliptic surfaces with $b^+>1$}},
Duke Math. J. \textbf{75} (1994), 1--50.

\bibitem{SS6} A. I. Stipsicz and Z. Szab\'o,
\href{https://doi.org/10.2140/gt.2005.9.813}{\emph{An exotic smooth structure on $\CP^2\#6\overline{\CP}^2$}},
Geom. Topol. \textbf{9} (2005), 813--832.

\bibitem{Sym3} M. Symington,
\href{https://doi.org/10.1016/S0166-8641(97)00197-1}{\emph{A new symplectic surgery: the $3$-fold sum}},
Topology Appl. \textbf{88} (1998), 27--53.

\bibitem{SymRB} M. Symington,
\href{https://doi.org/10.4310/jdg/1214424968}{\emph{Symplectic rational blowdowns}},
J. Differential Geom. \textbf{50} (1998), 505--518.

\bibitem{SymGen} M. Symington,
\href{https://msp.org/agt/2001/1-1/agt-v1-n1-p26-p.pdf}{\emph{Generalized symplectic rational blowdowns}},
Algebr. Geom. Topol. \textbf{1} (2001), 503--518.

\bibitem{Sz} Z. Szab\'o,
\href{https://doi.org/10.4310/MRL.1996.v3.n6.a2}{\emph{Exotic $4$-manifolds with $b_2^+=1$}},
Math. Res. Lett. \textbf{3} (1996), 731--741.

\bibitem{T1} C. H. Taubes,
\emph{The Seiberg--Witten invariants and symplectic forms},
Math. Res. Lett. \textbf{1} (1994), 809--822.

\bibitem{T2} C. H. Taubes,
\emph{More constraints on symplectic forms from Seiberg--Witten invariants},
Math. Res. Lett. \textbf{2} (1995), 9--13.

\bibitem{Wit} E. Witten,
\href{https://doi.org/10.4310/MRL.1994.v1.n6.a13}{\emph{Monopoles and four-manifolds}},
Math. Res. Lett. \textbf{1} (1994), 769--796.

\end{thebibliography}
\end{document}